\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,mathrsfs,microtype}
\usepackage[margin=1.13in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Yan-cheng Lin},pdfdisplaydoctitle=true,pdftitle={Rota's basis conjecture for three repeated bases}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Three repeated bases]{Rota's basis conjecture for three repeated bases}
\author{Yan-cheng Lin}
\address{Anhui University of Chinese Medicine, China (present affiliation)}
\email{lin522026298@outlook.com}
\urladdr{https://orcid.org/0009-0000-8474-1268}
\date{December 13, 2026}
\begin{document}
\begin{abstract}
Let \(P,Q,X\) be bases of a rank-\(n\) matroid and let \(a+b+c=n\).
Form an array with \(a\) rows equal to \(P\), \(b\) equal to \(Q\),
and \(c\) equal to \(X\). We prove that each row can be ordered so
that every column is a basis. The multiplicities are arbitrary and
the three bases may overlap. We first arrange two of the bases so
that a family of rank inequalities holds simultaneously in every
contraction. Matroid partition then fills the remaining rows. The
main construction pairs columns whose unions are bases and uses
the intersections to control the rank lost in an unpaired column.
\end{abstract}
\maketitle

\section{Introduction}

How much freedom does repetition give in Rota's basis conjecture?
For \(n\) identical rows, cyclic shifts suffice. For two kinds of row,
one may place all the entries of the first kind cyclically and use
matroid partition to supply the rest. With three kinds, the first two
must be coordinated. We prove that this can always be done.

\begin{theorem}\label{thm:main}
Let \(M\) be a finite matroid of rank \(n\ge 1\). Suppose that the
\(n\) rows of a square array are bases of \(M\) and that, upon
replacing each entry by its parallel class, at most three distinct
sets occur as rows. The entries within each row can be permuted so
that all \(n\) columns are bases.
\end{theorem}

Rota's conjecture asks for the same conclusion with arbitrary rows.
For general matroids, Montgomery and Sauermann~\cite{MS} obtain
\((1-o(1))n\) disjoint transversal bases. Theorem~\ref{thm:main}
is exact in every rank under a restriction on the number of different
rows. A different problem involving three bases occurs in
Chow's reduction~\cite{Chow}. There the output consists of three
bases subject to prescribed positions for certain elements. Here
the three bases describe the input, and the number of output bases
is the rank.

The main point is visible already when the row multiplicities are
\(1,4,2\). The seven columns must each take one entry from the
first basis and four from the second. We group six columns in pairs.
Within a pair the five-element sets together form a basis of size
seven, with three entries in common. These common entries can be
chosen to compensate for the two missing entries in the last
column, simultaneously after every contraction. We give the
general construction in Section~\ref{sec:pairs}. Equal
multiplicities require a separate argument when the rank is odd.

\section{Filling the last group of rows}\label{sec:fill}

Select representatives \(P,Q,X\) for the three kinds of row, of
multiplicities \(a,b,c\), respectively. We may work with disjoint
labelled copies of these three bases, making occurrences of the same
element parallel. In the final array we can restore each original
row by replacing every representative with the entry of that row
in its parallel class. Neither operation changes the ranks of the
sets under consideration.

For the moment, ignore the order of rows of the same kind.
In each column we want \(a\) elements of \(P\), \(b\) of \(Q\)
and \(c\) of \(X\), together forming a basis. Across all columns,
each \(p\in P\) must be used \(a\) times, and likewise for \(Q,X\).
These conditions suffice. Indeed, the bipartite incidence graph
between the columns and \(P\) is \(a\)-regular, so its edges split
into \(a\) perfect matchings by Hall's theorem. Each matching gives
one row. Repeat for the other two kinds.

Write \(r\) for the rank function. For \(T\subseteq E(M)\), put
\[
  \rho_T(S)=r(S\cup T)-r(T),\qquad q_T=n-r(T).
\]
Thus \(\rho_T\) is rank in the contraction by \(T\), extended by
zero on \(T\). We use the matroid partition theorem~\cite{EF} in
the following form. For matroids on the same finite set with rank
functions \(r_i\), the set partitions into independent sets, one
for each matroid, if and only if \(\sum_i r_i(Y)\ge |Y|\) for
every subset \(Y\).

\begin{lemma}\label{lem:complete}
Let \(D_1,\ldots,D_\ell\) be independent sets disjoint from a
labelled basis \(X\). Suppose \(\sum_i(n-|D_i|)=cn\) for an
integer \(c\ge 0\). They can be extended to bases by using each
element of \(X\) exactly \(c\) times if and only if
\begin{equation}\label{eq:fill}
 \sum_i \rho_T(D_i) \ \ge\ (\ell-c)q_T
       \qquad (T\subseteq X).
\end{equation}
\end{lemma}
\begin{proof}
On \(c\) labelled parallel copies of \(X\) take the matroids
induced by \(M/D_i\). A subset projecting onto \(T\subseteq X\)
has rank \(r(T)+\rho_T(D_i)-|D_i|\) in the \(i\)th matroid.
Among such subsets the largest has size \(c|T|\).
For \(c>0\), summing and using \(r(T)=|T|\) gives
exactly~\eqref{eq:fill}. The total number of elements equals the
sum of the available capacities, so each extension is a basis.
If \(c=0\), all the \(D_i\) are already bases and equality holds.
\end{proof}

We use the lemma in two ways. For \(n\) sets \(D_i\) of size
\(a+b\) it suffices to prove
\begin{equation}\label{eq:goal}
       \sum_i \rho_T(D_i)\ \ge\ (a+b)q_T\qquad(T\subseteq X).
\end{equation}
The inequality at \(T=\varnothing\) already ensures independence.
For the second use, let \(V_1,\ldots,V_\ell\) be subsets of \(Q\)
in which each element of \(Q\) appears \(s\) times. For every
\(T\subseteq E(M)\), take a basis of the contraction by \(T\)
from \(Q\). Counting its occurrences gives
\begin{equation}\label{eq:cover}
       \sum_i \rho_T(V_i)\ge s q_T.
\end{equation}
The lemma with \(P\) in place of \(X\) therefore provides sets
\(H_i\subseteq P\) such that \(V_i\cup H_i\) are bases and each
element of \(P\) occurs \(\ell-s\) times.

This proves the two-kind case: take \(n\) cyclic intervals of size
\(b\) on \(Q\) and complete them from \(P\). Henceforth assume
all multiplicities are positive.

\section{Pairing the columns}\label{sec:pairs}

Put \(n=2L+e\), with \(e\in\{0,1\}\). In this section we assume the
three bases can be named so that
\begin{equation}\label{eq:range}
  a\le c\le L,\qquad a<c\ \text{if }e=1.
\end{equation}
In each pair of columns we will put disjoint \(a\)-subsets of \(P\)
and two \(b\)-subsets of \(Q\) with intersection of size \(n-2c\).
The union of the two \(Q\)-sets then has size \(n-2a\). We choose
these unions and intersections first.

If \(e=1\), select \(V_0\subseteq Q\) of size \(n-a\) and split
it as \(B_0\sqcup S_0\) of sizes \(b,c\). The single column will
use \(B_0\). If \(e=0\), put \(V_0=B_0=S_0=\varnothing\) and omit
index \(0\) whenever we form columns or complete sets to bases.

\begin{lemma}\label{lem:profiles}
There are \(L\) pairs \(I_i\subseteq V_i\subseteq Q\) of sizes
\(n-2c,n-2a\) such that each \(x\in Q\) occurs in the respective
families with multiplicities
\[
 d_I(x)=L-c+\mathbf{1}_{S_0}(x),\qquad
 d_V(x)=L+e-a-\mathbf{1}_{V_0}(x).
\]
\end{lemma}
\begin{proof}
Condition~\eqref{eq:range} gives \(0\le d_I(x)\le d_V(x)\le L\).
In particular, on \(S_0\) the difference \(d_V-d_I\) is
\(c-a-1\) when the single column is present. For each \(x\) prepare
\(d_I(x)\) tickets of the first kind, \(d_V(x)-d_I(x)\) of the
second and \(L-d_V(x)\) of the third. The three totals are
\[
 L(n-2c),\qquad 2L(c-a),\qquad 2La.
\]
Divide the tickets of each kind arbitrarily into groups of size
\(L\). The bipartite multigraph joining the elements of \(Q\)
to the groups by their tickets is \(L\)-regular. Decompose it into
\(L\) perfect matchings. In matching \(i\) take \(I_i\) to be the
elements assigned to a first-kind group and \(V_i\) to be those
assigned to a first- or second-kind group.
\end{proof}

Apply~\eqref{eq:cover} and Lemma~\ref{lem:complete} to the
\(L+e\) unions \(V_i\), including \(V_0\) when present.
Each element of \(Q\) occurs \(L+e-a\) times. The completing
sets \(H_i\subseteq P\) therefore use each \(p\in P\) exactly
\(a\) times. For \(i\ge1\), divide \(H_i\) into two equal parts
and divide \(V_i\setminus I_i\) into two equal parts. Each of the
two columns takes one part from each division and all of \(I_i\).
The resulting sets \(D_i^-, D_i^+\) have \(a\) entries from
\(P\) and \((c-a)+(n-2c)=b\) entries from \(Q\).
The single column, when present, takes \(D_0=H_0\cup B_0\).
Each \(x\in Q\) has been used
\(d_V(x)+d_I(x)+\mathbf{1}_{B_0}(x)=b\) times.

Fix \(T\subseteq X\), abbreviating \(\rho_T,q_T\) to \(\rho,q\).
Submodularity in the contraction gives
\[
   \rho(D_i^-)+\rho(D_i^+)\ \ge\ q+\rho(I_i),
\]
since the union is a basis before contraction. Take a maximal
independent subset of \(S_0\) in the contraction, and extend it to
a basis contained in \(Q\). Counting its elements in the
intersections yields
\[
    \sum_{i=1}^{L}\rho(I_i)\ \ge\ (L-c)q+\rho(S_0).
\]
The single column contributes at least \(q-\rho(S_0)\), since
\(D_0\cup S_0\) is a basis when \(e=1\). Thus the total is at
least \((2L+e-c)q\), as required by~\eqref{eq:goal}.

\section{Three equal multiplicities}\label{sec:equal}

Suppose \(a=b=c=m\), so \(n=3m\). When \(m=1\) this is
Chan's rank-three theorem~\cite{Chan}, also proved below. For \(m\ge2\), partition
\(Q=Q_1\sqcup Q_2\sqcup Q_3\) into sets of size \(m\), with
indices read modulo three. Fixing \(T\) as before, write
\[
  \Delta=\rho(Q_1)+\rho(Q_2)+\rho(Q_3)-q\ge0.
\]
We give two constructions with opposite errors in~\eqref{eq:goal}.

\smallskip
\noindent\emph{Three columns.}
Complete \(Q\setminus Q_i\) to a basis by a set \(P_i\subseteq P\)
for each \(i\), with the \(P_i\) partitioning \(P\).
This is possible by~\eqref{eq:cover} since each element of \(Q\)
occurs twice. Use the three sets \(P_i\cup Q_{i+1}\).
Each element of \(P,Q\) occurs once, and their total projected rank
is at least
\[
   \sum_{i=1}^3\bigl(q-\rho(Q_{i+2})\bigr)=2q-\Delta.
\]

\smallskip
\noindent\emph{Six columns.}
Now complete \(Q_i\) to a basis by \(H_i\subseteq P\), with each
element of \(P\) used twice. Put \(P'_i=P\setminus H_i\). The
three \(P'_i\) partition \(P\). Take all six sets
\(Q_i\cup P'_j\), \(i\ne j\). Each element of \(P,Q\) occurs twice.
For fixed \(i\) the two sets have union \(Q_i\cup H_i\) and
intersection \(Q_i\), giving a total projected rank over all six of
at least
\[
       \sum_{i=1}^3\bigl(q+\rho(Q_i)\bigr)=4q+\Delta .
\]

Use \(\lfloor m/2\rfloor\) copies of the six-column construction,
and one three-column construction if \(m\) is odd. This uses
exactly \(3m\) columns and every element of \(P,Q\) exactly \(m\)
times. If \(m\) is odd it is at least three, so the excess from
the six-column construction offsets the shortfall in the other.
Crucially, we used the same partition of \(Q\) throughout.
Hence the total is at least \(2mq\) for every \(T\), proving
\eqref{eq:goal}.

\section{Reduction along the most frequent basis}

The last case has two equal small multiplicities. We first record
a way of splitting a basis across two contractions.

\begin{lemma}\label{lem:divide}
Let \(Q=U\sqcup V\) be a basis, and let \(P\) be a disjoint
basis. There is a partition \(P=P_U\sqcup P_V\) such that \(P_U\)
is a basis of \(M/V\) and \(P_V\) is a basis of \(M/U\).
\end{lemma}
\begin{proof}
For \(Y\subseteq P\), submodularity gives
\[
 r_{M/V}(Y)+r_{M/U}(Y)
 =r(Y\cup V)+r(Y\cup U)-n\ \ge\ r(Y)=|Y|.
\]
Apply matroid partition and use \(|P|=|U|+|V|\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We induct on \(n\). With at most two kinds the result follows from
Section~\ref{sec:fill}, including \(n=1,2\). With three positive
multiplicities and \(n\) even, name the largest \(b\) and order the
other two as \(a\le c\). Then~\eqref{eq:range} holds.
For \(n\) odd, equal multiplicities are covered by
Section~\ref{sec:equal}. If all multiplicities are at most \(L\)
and they are not all equal, take the smallest for \(a\) and largest
for \(c\). If one exceeds \(L\) and the other two differ, take the
largest for \(b\) and the other two in increasing order for \(a,c\).
These cases all follow from Section~\ref{sec:pairs}.

It remains to handle \(n=b+2a\) with \(b>2a\) and \(c=a\).
Partition \(Q=U\sqcup V\), with \(|U|=2a\) and \(|V|=b\).
Apply Lemma~\ref{lem:divide} to \(P\) and to \(X\). In \(M/V\)
use \(a\) copies each of \(P_U,X_U\). In \(M/U\) use \(a\)
copies each of \(P_V,X_V\) and \(b-2a\) copies of \(V\).
Both ranks are smaller than \(n\), so induction supplies the two
arrays.

Adjoin \(V\) to each of the first \(2a\) columns and \(U\) to
each of the other \(b\) columns. These are bases of \(M\) by
contraction. Each column contains \(a,b,a\) elements of \(P,Q,X\),
respectively. Every element of \(U\) occurs \(b\) times and every
element of \(V\) occurs \(2a+(b-2a)=b\) times. The counts on
\(P,X\) are unchanged. The matchings of Section~\ref{sec:fill}
restore the rows and finish the proof.
\end{proof}

\section{A rank-three argument}

We give an argument for Chan's rank-three theorem~\cite{Chan}
in the notation of Section~\ref{sec:fill}.
We need a pairing of \(P\) with \(Q\) whose three pairs \(D_i\)
satisfy \(\sum_i\rho_T(D_i)\ge2q_T\) for all \(T\subseteq X\).

First split \(P\cup Q\) into two bases, with two elements of \(P\)
in the first and two of \(Q\) in the second. Such a split follows
from Lemma~\ref{lem:divide} by dividing \(Q\) into a singleton
and a pair. Write the bases as \(H+p,H'+u\), where \(p\in P\),
\(u\in Q\) and \(H,H'\) each meet both rows. Try the three pairs
\(H,H',\{p,u\}\). For a given \(T\), the first two projected
ranks are each at least \(q_T-1\), and a drop from \(q_T\) forces
the corresponding extra element to have positive projected rank.
Consequently failure requires
\[
 \rho_T(H)=\rho_T(H')=q_T-1,\qquad
 \rho_T(\{p,u\})=1,\qquad \rho_T(p)=\rho_T(u)=1,
\]
where singleton braces are suppressed. It follows that \(T\) lies
in the closure of each of \(H,H'\) and that \(p,u\) are parallel
after contracting \(T\). Since \(p\) is outside the closure of
\(H\), so is \(u\), and likewise \(p\) is outside the closure
of \(H'\). Thus exchanging \(p,u\) preserves both bases.

If no pairing succeeds, every such exchange is possible in every
split of this kind. Then all mixed triples in \(P\cup Q\) are
bases. Indeed, to change one of the two \(P\)-elements of the first
basis, exchange it with a \(Q\)-element from the second basis.
Exchange that incoming element back for the desired \(P\)-element.
To change the single \(Q\)-element instead, use the same first
move and then exchange the old \(Q\)-element for the departing
\(P\)-element. These operations reach all triples with two
\(P\)-elements, and complements give the remaining mixed triples.

Hence every triple of the six elements is independent. For
\(|T|=2\) at most two of them lie in the closure of \(T\), so
at least two pairs have positive projected rank. For \(T\) empty
or \(T=X\) the bound is automatic. A singleton \(T\) can obstruct
a pairing only if all three pairs have projected rank one. If
one of the six elements is in the closure of \(T\), the two
pairs avoiding it have projected rank two. Otherwise every
parallel class on the six elements after contraction has size at
most two. Thus each singleton rules out at most one pairing.
There are three singletons and six pairings, a contradiction.

\par\medskip\begingroup\hyphenpenalty=10000\noindent\textbf{AI assistance.} GPT-series agents (OpenAI Codex) provided assistance. The author is responsible for the manuscript and accompanying code.\par\endgroup

\end{document}